\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.08in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Rational Optima and Second-Order Arithmetic in Three-Graph Profiles},pdfauthor={Sayed Barez},
 pdfsubject={Graph homomorphisms, entropy inequalities and second-order arithmetic}}
\newtheorem{thm}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\newtheorem{cor}[prop]{Corollary}
\theoremstyle{remark}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\cS}{\mathcal S}
\newcommand{\cU}{\mathcal U}
\newcommand{\TC}{\operatorname{TC}}
\newcommand{\homc}{\operatorname{hom}}
\newcommand{\ga}{\Gamma}
\allowdisplaybreaks[1]
\title{\LARGE Rational Optima and Second-Order Arithmetic\\[3pt]in Three-Graph Profiles}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We construct three fixed connected simple graphs for which the sharp exponent in a family of homomorphism inequalities is rational at every nonnegative rational argument and uniformly computable to any prescribed accuracy. Computing the exact fraction on integer arguments has the Turing degree of the halting problem. The same graphs work for homomorphism counts and densities. For either associated closed logarithmic cone, the first-order theory of the ordered additive group of the reals expanded by the cone predicate is computably interreducible with true full second-order arithmetic. Three graphs are necessary for this interpretation. The construction assigns a small additional gain to a computation precisely when it halts, and recovers integer ratios from the slopes of exposed segments.
\end{abstract}

\section{Introduction}

For finite simple undirected graphs $G,\ga$ with $|V(\ga)|=N>0$, let
\[
 h(G,\ga)=\homc(G,\ga),\qquad t(G,\ga)=N^{-|V(G)|}h(G,\ga),
\]
where $\homc$ counts vertex maps that preserve edges. Fix three source graphs
$G_0,G_1,G_2$ of the same order and abbreviate the counts and densities by
$h_i$ and $t_i$. For $q\ge0$ consider the sharp exponents in
\begin{equation}\label{eq:opt}
             h_1^q h_2\ge h_0^{\,a(q)},\qquad
             t_1^q t_2\ge t_0^{\,b(q)}
             \qquad\text{for every finite host }\ga .
\end{equation}
We seek the largest admissible $a(q)$ and the smallest admissible $b(q)$.
At $q=0$ we omit the first factor. Our examples have $h_i>0$ for all $i$,
$h_0>1$ and $0<t_0<1$ whenever $h_0>0$. The exponents will be positive,
so hosts with $h_0=0$ impose no restriction.

\begin{thm}\label{thm:main}
There are three fixed connected simple graphs of equal order and size for which both
functions in \eqref{eq:opt} take rational values at every $q\in\Q_{\ge0}$. Both admit uniform
approximation to error $2^{-p}$ given $q,p$. Computing either exact reduced fraction on
positive integer inputs has the Turing degree of the halting problem.
\end{thm}

The reduction uses one integer $j$ as input. A prescribed computation can add a
positive rational amount to a known baseline, with the amount tending to zero as the running
time increases. The exact fraction detects whether this addition was made. We will also read
arithmetic from the geometry of the two profiles.

\subsection{Two logarithmic cones}

All logarithms are to base two. Write $T_c$ for the closure in $\R^3$ of all positive real
multiples of $(\log h_0,\log h_1,\log h_2)$, taking the hosts with positive counts. Define
$T_d$ in the same way from $(-\log t_0,-\log t_1,-\log t_2)$. These are convex cones. The
categorical product of hosts multiplies each coordinate before taking logarithms, so integer
sums of the log vectors occur, and rescaling and closure give every nonnegative real
combination. We use the sign convention for densities that places both cones in the
nonnegative orthant.

\begin{thm}\label{thm:logic}
The same triple in Theorem~\ref{thm:main} can be chosen so that for either $T=T_c$ or $T=T_d$
the first-order theory of
\[
                          (\R,+,<,0,T)
\]
is computably interreducible with the set of true sentences of full second-order arithmetic.
The interpretation works without naming a unit. The same conclusion holds with $1$ named.
Three is the least number of graphs for either conclusion.
\end{thm}

Here full second-order arithmetic uses the standard natural numbers and \emph{all} subsets of
$\N$. The predicate is the closed cone. The finite graphs enter through the counts as the
host varies.

\subsection{The exact formula}

For $h_0>0$ set
\[
 x=\log(h_0/h_1),\quad y=\log(h_0/h_2),\qquad
 z_c=\log h_0,\quad z_d=-\log t_0 .
\]
The ratios $h_0/h_i$ and $t_0/t_i$ coincide by equality of orders. Write
\[
            F_\sigma(q)=\sup_{\ga:\,h_0>0}
                      \frac{qx+y}{z_\sigma},\qquad \sigma\in\{c,d\}.
\]
Thus $a(q)=q+1-F_c(q)$ and $b(q)=q+1+F_d(q)$. Let $s_+=\max(s,0)$.

\begin{thm}\label{thm:formula}
Let $A\subseteq\Z_{>0}$ be computably enumerable. From a program enumerating $A$ one can
effectively construct a triple as above and positive integers $K_c,K_d$ such that, for every
real $q\ge0$,
\begin{equation}\label{eq:profile}
 \begin{aligned}
  K_c F_c(q)=K_d F_d(q)&=f(q),\\
  f(q)&=\sum_{n\ge1}4^{-n}
      \left(\max(q,n)+\beta_n\left(\frac14-\frac{|q-n|}{2}\right)_+\right).
 \end{aligned}
\end{equation}
The $\beta_n$ are uniformly approximable dyadic rationals in $[0,1/4]$ with $\beta_n>0$
precisely when $n\in A$. The graphs may have diameter two and any prescribed lower bound on
their vertex connectivity.
\end{thm}

For a positive integer $j$ put $B_j=j/3+4^{1-j}/9$. The baseline at $j$ is
\[
     \sum_{n\ge1}4^{-n}\max(j,n)
          =\frac j3+4^{-j}\sum_{s\ge1}s4^{-s}=B_j.
\]
Consequently $f(j)=B_j+4^{-j-1}\beta_j$, and \emph{each} of the following universal
inequalities holds exactly when $j\notin A$.
\begin{equation}\label{eq:tests}
       h_1^j h_2\ge h_0^{\,j+1-B_j/K_c},\qquad
       t_1^j t_2\ge t_0^{\,j+1+B_j/K_d}.
\end{equation}
If $j\in A$, strict excess of the supremum gives a violation on a finite host. Only the
exponents vary in these tests.

\subsection{Relation to earlier work}

Blekherman, Raymond, Singh and Thomas \cite{brst} study graph profiles through
tropicalization. The three-graph example in \cite{three} exhibits nonpolyhedral cones for
both counts and densities. Chen \cite{bag} proves undecidability results for homomorphism
inequalities, including a family on four fixed graphs. His construction of universal linear
images of entropy and rank cones \cite{linear} supplies the local simulation underlying our proof.

We combine three possible allocations of the same entropy at each height $n$.
Two give the returns $q$ and $n$. The third gives $(q+n)/2+1/4$ on a fraction of the
available entropy determined by a computation. It improves the other two only on
$(n-1/2,n+1/2)$. This is the source of both rationality and the additional slopes of the boundary.

Sections~\ref{sec:machine}--\ref{sec:cost} construct two integer linear entropy forms with a
common joint entropy denominator. Sections~\ref{sec:blocks}--\ref{sec:sharp} turn these into
ordinary graphs with exact normalizations for counts and densities. Section~\ref{sec:logic}
recovers arithmetic from the slopes. Appendix~\ref{sec:local} proves the version of the local
simulation used here.

\section{A finite entropy simulation}\label{sec:machine}

For a finite family of finite-valued random variables indexed by $I$, write $H(S)$ for the
entropy of the subtuple indexed by $S\subseteq I$. An integer linear entropy form is an
integral linear combination of these coordinates. We use $H(U\mid V)=H(U,V)-H(V)$, the mutual
information $I(U;V)=H(U)-H(U\mid V)$ and the total correlation
\[
        \TC(U_1,\ldots,U_k)=\sum_i H(U_i)-H(U_1,\ldots,U_k).
\]
A binary linear law is the joint law of linear maps of a uniform vector over $\F_2$. Its
entropies are the dimensions of the corresponding spaces of linear forms.

\subsection{Configurations and instructions}

A configuration consists of a control, a head site $h\in\Z$ and one or two stacks. A stack of
length $n$ on side $d\in\{-1,1\}$ has depths $0,\ldots,n$, placed at $h+dj$ for depth $j$.
The top has depth zero, and depth $n$ carries the bottom symbol $\bot$. The two stacks
describe tape squares strictly to the left and right of the scanned square. The symbol on the
scanned square is kept in the control. A one-sided configuration uses only the right stack.

A rule has $k$ source slots and $l$ target slots with $k,l\ge1$ and $k+l\le3$. Each slot
specifies a control, and controls may repeat. The source slots use the same stack contents.
Each rule specifies the top of every active stack, including $\bot$ when empty. All target
slots undergo the same stack update.
\begin{itemize}
\item A stationary right-stack rule preserves the head and the word.
\item A right-stack push moves the head left one site and prepends a specified letter. A
right-stack pop moves the head right one site and deletes a prescribed nonbottom letter.
\item A two-sided move to $h+s$, $s=\pm1$, pops side $s$ if nonempty and pushes the written
letter on side $-s$. An empty popped side remains empty.
\end{itemize}
Thus a retained letter stays at the same physical site. The bottom of an empty popped side
moves to the new head.

\begin{lem}[Local simulation]\label{lem:local}
For a finite list of rules and designated entry controls one can construct a finite tuple of
variables with a nonnegative integer linear entropy form $\Delta$ having the following
properties. Write $e=4096\Delta$.

\smallskip
\noindent\emph{Inequalities.} For every finite joint law on this tuple there are nonnegative
potentials $\phi$ on configurations, bounded by the sum of six frame entropies, such that
\begin{equation}\label{eq:local}
          \sum_{\rm source}\phi\le
                  \sum_{\rm target}\phi+m e
\end{equation}
for every rule, where $m$ is the number of sites in the union of the two occupied intervals.
The potentials are invariant under even translation. Dropping the left stack can only
increase the potential, by at most $3\Delta$ at a designated entry with empty left stack.
Empty-stack potentials at site zero are integer linear entropy forms on the original tuple.

\smallskip
\noindent\emph{Finite models.} A root is a copy of a label consisting of a control and two
words. Consider a finite multiset of roots, with empty left stack at each designated entry.
For each rule require a single injection of all matching pairs
\[
   (\text{source slot},\text{root})\longmapsto
   (\text{target slot},\text{root})
\]
respecting the specified controls and the update of the active stacks. Different rules may
reuse roots. Then a binary linear law exists with $\Delta=0$. Each of the six independent
frames has one bit per root and one additional bit per positive depth of either stack,
including the bottom at positive depth. All other variables are linear functions of the
frames. Each empty-stack potential at zero is three times the number of matching roots with
the active words empty. In each of three columns the evidence for the test consists of
projections of its own frame jointly omitting exactly those root coordinates.
\end{lem}

Appendix~\ref{sec:local} proves the lemma by adapting Chen's local information inequalities
\cite[Lemma~2]{linear}. A repeated source slot gives a factor of two in \eqref{eq:local}.
Reading a sequence of such instructions backwards therefore discounts its errors geometrically.

\subsection{The program}

Fix a program enumerating $A$. Simulate it on a left-bounded tape. Its designated
entry control $J$ reads the left sentinel, with empty left stack and $n$ letters $a$ on the
right. It halts precisely for $n\in A$. It never visits a negative tape square relative to
its sentinel. Upon halting, after at least two moves, it has returned to the sentinel in a
fresh control $O$, with right word
\[
                    w_n=a^n b^{2r_n},\qquad L_n=n+2r_n.
\]
Enumerate $A$ while retaining an input bit track on the original $n$ squares. A move beyond
the current right end is detected by the empty right stack. Keep the parity
of the number of extra squares in control. On success sweep to the farthest visited square,
extend by one if necessary, then sweep home writing $a$ on input squares and $b$ elsewhere. A
preliminary out-and-back guarantees the minimum time. The sentinel, control, working tracks
and final letters can all be taken from one finite alphabet. Use distinct controls for the
preliminary, simulation and cleanup phases and do not reenter $J$. There is no outgoing
machine step from $O$. Use a separate two-sided rule with two identical source slots and one
target slot for each transition and pair of top symbols. On moving into an empty side the
scanned symbol becomes blank. Auxiliary states implement stationary tape
operations by excursions and returns. Write $T_n$ for its move count when it halts. Set
\begin{equation}\label{eq:beta}
 \beta_n=2^{n-L_n-T_n}\quad(n\in A),\qquad \beta_n=0\quad(n\notin A).
\end{equation}
Thus $\beta_n\le1/4$. These coefficients are uniformly approximable by cutting off the
simulation, since $\beta_n\le2^{-T_n}$ on halting. Exact positivity can still be undecidable.

\section{Three allocations at each height}

\subsection{Bounding the capacity of a computation}

Words are written top first. We denote a potential by its control with a subscript giving the
right word. Put $M=D_\varnothing$, the potential of a new control $D$. For each top in $\{a,b\}$
use the one-sided rules
\[
              D,D\longrightarrow U,\qquad U\xrightarrow{\rm pop}D .
\]
At top $a$ add $O\to D$. Unless marked otherwise arrows are stationary. For a word $w$ in
$a,b$, with head at $-|w|$, \eqref{eq:local} gives
\begin{equation}\label{eq:capacity}
       D_w\le 2^{-|w|}M+2(|w|+1)e .
\end{equation}
Indeed iterate $D_w\le D_{\mathrm{tail}(w)}/2+(|w|+1)e$.

Use subscripts $n$ for the right word $a^n$, head $-n$. The entry comparison bounds $J_n$ by
the initial two-sided potential plus $3\Delta$. After $t$ moves the union for the next move
has length at most $n+t+2$, so the total discounted error is at most $(n+3)e$. For a
nonhalting run the remainder after $t$ steps is bounded by $2^{-t}$ times the sum of frame
entropies. For a halting run drop left evidence at $O$, translate from head $-n$ to $-L_n$ by
the even difference, and apply $O\to D$ and \eqref{eq:capacity}. Since $L_n\le n+T_n$, this gives
\begin{equation}\label{eq:entry}
                 J_n\le 2^{-n}\beta_n M+10(n+2)e.
\end{equation}
At top $a$ add the stationary one-sided rules
\[
 A',B'\to R,\quad R,J\to D,\quad L,L\to J,\quad C,C\to L .
\]
Write $a_n,b_n',j_n$ for $A'_n,B'_n,J_n$, with all three interpreted as zero for $n=0$.
Equations \eqref{eq:local}, \eqref{eq:capacity} and \eqref{eq:entry} give for $n\ge1$
\begin{equation}\label{eq:allocation}
 a_n+b_n'+j_n\le 2^{-n}M+4(n+2)e,\qquad
 j_n\le 2^{-n}\beta_n M+10(n+2)e.
\end{equation}
Here $R$ combines the first two allocations, and the rule $R,J\to D$ makes them share
capacity with the third. Only the third allocation depends on whether the computation halts.

\subsection{Two output coordinates}

At top $a$ use the following additional one-sided rules
\[
 \begin{array}{lll}
 X\to G_x,T_x &G_x\to A',L & T_x,T_x\to P_x\\
 Y\to G_y,T_y &G_y\to B',L & T_y,T_y\to P_y\\
 Z\to C,T_z   &V\to Y,Z    & T_z,T_z\to P_z .
 \end{array}
\]
At the bottom replace the left column by $X\to T_x,\ Y\to T_y,\ Z\to T_z$, omit the middle
one and keep the right one. At either top $a$ or bottom add
\[
 P_x\xrightarrow{\rm push\ a}X,\quad
 P_y\xrightarrow{\rm push\ a}Y,\quad
 P_z\xrightarrow{\rm push\ a}V .
\]
Here $X_n,Y_n,Z_n$ denote potentials, with each control indexed by the right word $a^n$
and head $-n$. Applying \eqref{eq:local} gives
\begin{equation}\label{eq:recurrence}
\begin{aligned}
 X_n&\le a_n+j_n/2+X_{n+1}/2+6(n+2)e,\\
 Y_n&\le b_n'+j_n/2+Y_{n+1}/2+6(n+2)e,\\
 Z_n&\le j_n/4+(Y_{n+1}+Z_{n+1})/2+6(n+2)e .
\end{aligned}
\end{equation}
For instance $C_n\le j_n/4+3(n+1)e/4$ at positive height, and $V_{n+1}\le Y_{n+1}+Z_{n+1}+(n+2)e$.

For a fixed law all potentials are bounded, so the remainders tend to zero on iteration.
Inserting the second line into the third counts $n$ occurrences of the gain at height $n$. Hence
\[
 X_0\le\sum_{n\ge1}2^{-n}(a_n+j_n/2)+200e,\qquad
 Z_0\le\sum_{n\ge1}2^{-n}\big[n(b_n'+j_n/2)+j_n/4\big]+200e .
\]
Indeed the errors for the second bound sum to at most $6e\sum_{n\ge0}(n+1)(n+2)2^{-n}=96e$.

For each $n$ first trim $j_n$ to its exact bound in \eqref{eq:allocation} without the error,
then trim any excess of the total above $2^{-n}M$. This loses at most $14(n+2)e$ in total
mass at that height. Thus each displayed gain has accumulated error less than $1000e$ after
trimming. Indeed the loss before multiplication by $e$ is bounded by
$14\sum_{n\ge1}(n+1)(n+2)2^{-n}$ in either coordinate, in addition to the original error of
at most $200$. After the common factor $2^{-n}$ from iteration is removed, the respective
returns per unit of $a_n,b_n',j_n$ in $qX_0+Z_0$ are
\[
              q,\qquad n,\qquad (q+n)/2+1/4 .
\]
The third can receive at most a fraction $\beta_n$ of capacity, while either of the first two
can absorb the remainder. The excess of the third over the better ordinary choice is
$1/4-|q-n|/2$, as shown in Figure~\ref{fig:gain}. The capacity bound supplies the second
factor $2^{-n}$ in $4^{-n}$. Thus
\begin{equation}\label{eq:upper}
                   qX_0+Z_0\le f(q)M+1000(q+1)e.
\end{equation}
In particular $f(q)\le q+1$, by bounding each of the three returns by $q+n$ for $n\ge1$.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{0.95pt}
\begin{picture}(420,172)
\small
\put(98,165){\makebox(0,0){Returns relative to $n$}}
\put(325,165){\makebox(0,0){Gain per unit of the third choice}}
\thinlines
\put(98,151){\makebox(0,0){\tiny$\blacktriangle$}}
\put(197,80){\makebox(0,0){\tiny$\blacktriangleright$}}
\put(98,15){\line(0,1){136}}
\put(6,80){\line(1,0){191}}
\linethickness{0.62pt}
\qbezier[580](8,20)(98,80)(188,140)
\qbezier[580](8,70)(98,100)(188,130)
\thinlines
\put(166,144){\makebox(0,0){$y=s$}}
\put(164,101){\makebox(0,0)[l]{$s/2+1/4$}}
\put(194,70){\makebox(0,0){$s$}}
\put(92,88){\makebox(0,0){$0$}}
\multiput(38,80)(0,-4){13}{\line(0,-1){1.8}}
\multiput(158,120)(0,-4){23}{\line(0,-1){1.8}}
\put(38,17){\makebox(0,0){$-1/2$}}
\put(158,17){\makebox(0,0){$1/2$}}
\put(38,80){\makebox(0,0){\small$\bullet$}}
\put(158,120){\makebox(0,0){\small$\bullet$}}
\put(325,145){\makebox(0,0){\tiny$\blacktriangle$}}
\put(418,48){\makebox(0,0){\tiny$\blacktriangleright$}}
\put(325,33){\line(0,1){112}}
\put(232,48){\line(1,0){186}}
\put(414,38){\makebox(0,0){$s$}}
\put(317,121){\makebox(0,0)[r]{$1/4$}}
\put(265,33){\makebox(0,0){$-1/2$}}
\put(385,33){\makebox(0,0){$1/2$}}
\put(315,37){\makebox(0,0){$0$}}
\thicklines
\put(235,48){\line(1,0){30}}
\qbezier[180](265,48)(295,78)(325,108)
\qbezier[180](325,108)(355,78)(385,48)
\put(385,48){\line(1,0){27}}
\put(265,48){\makebox(0,0){\small$\bullet$}}
\put(385,48){\makebox(0,0){\small$\bullet$}}
\put(325,108){\makebox(0,0){\small$\bullet$}}
\end{picture}
\caption{With $s=q-n$, the third return exceeds both ordinary returns exactly when $|s|<1/2$.
Its contribution to $f(q)$ is the right-hand function multiplied by $4^{-n}\beta_n$.}
\label{fig:gain}
\end{figure}

\subsection{Finite witnesses for the upper bound}

Fix $q$ and truncate at $n\le N$. Assign rational multiplicities to roots, to be cleared by
one common factor $Q$. The units below are root multiplicities, so the empty $D$-potential
after clearing will be $3Q$.

\begin{enumerate}
\item Use capacity $D_w=2^{-|w|}$ at every $a^i b^j$ through the maximum of $N$ and the
finitely many required halt lengths. On nonempty words use $U_w=2D_w$. The set is closed
under removal of the top. Each pop rule fixes its popped letter, hence has distinct
destinations on different words.
\item At $1\le n\le N$ maximize the three returns above for capacity $2^{-n}$. Take
$j_n=\beta_n2^{-n}$ where the third has strictly positive advantage, zero otherwise. Give the
remainder to an ordinary maximizing choice, breaking ties arbitrarily. Set $R_n=a_n+b_n',
L_n^{\rm ctrl}=j_n/2, C_n=j_n/4$, where the superscript distinguishes the control from the
tape length.
\item For $j_n>0$, include the computation at time $t=0,\ldots,T_n$ with multiplicity $2^t
j_n$, using $J_n$ itself at time zero. Every move has exactly the capacity required for both
source slots. Allocate disjoint roots at distinct occurrences, even when labels coincide. The
program is deterministic, so these are all matching machine guards. At $O$ the multiplicity
is $2^{-L_n}$, and the words $a^n b^{2r_n}$ are distinct. Thus $O\to D$ is jointly injective.
Reuse of capacity by other rules is allowed. All entry roots have empty left stack.

\item Solve \eqref{eq:recurrence} backwards with equality and zero error, starting with zero
at height $N+1$. At positive heights take $G_x=A'+L,G_y=B'+L,V=Y+Z$ as multiplicity
identities. At each height take $P_x,P_y,P_z$ equal to the next-height $X,Y,V$, and
$T_x,T_y,T_z$ equal to half the corresponding $P$. All unlisted counts vanish. These
equalities realize every stationary rule by a partition or bijection of slots. Push
destinations from distinct words are distinct. Outside the machine and its terminal test, the
only auxiliary controls with non-unary words are $D,U$.

\end{enumerate}

We bound the dimension of one frame before clearing denominators. The $D,U$ controls together
use at most $3\sum_{\ell\ge0}(\ell+1)^2 2^{-\ell}=36$ bits per frame in these units. A
computation costs at most $2(L_n+1)2^{-L_n}\le2(n+1)2^{-n}$ as its visited segment only
grows. Summing costs at most 6. The remaining controls satisfy $X_n,Y_n\le (4/3)2^{-n}$ by
geometric summation. The $Z_n$ bound follows by summing $\sum_{r\ge0}(r+1/4)4^{-r}=7/9$ times
$2^{-n}$. Each of fewer than 30 remaining controls costs at most $4\cdot2^{-n}$ roots at
height $n$. Thus per frame the dimension is below $1000Q$. In particular the six frames fit
into $P(3Q)$ bits with $P=4096$, regardless of the halting times, the heights or $q$.

Lemma~\ref{lem:local} gives $\Delta=0$, $M=3Q$, and
\begin{equation}\label{eq:finite}
           (qX_0+Z_0)/M=f_N(q),
\end{equation}
the partial sum of \eqref{eq:profile} through $N$. This is an existence argument for a finite
law at each truncation. For a strict violation at one specified halting index, its own finite
computation and the ordinary choices at all other levels suffice.

\section{Normalization by joint entropy}\label{sec:cost}

Fix $P=4096$. For the empty-stack test at $D$ write $B=(X^c)_{c=1}^3$ for the frames at zero,
$E=(E_c)_c$ for their evidence. Thus $M=\sum_c H(X^c\mid E_c)$. Add $W_i$ for $1\le i\le P$,
$V_i'$ for $2\le i\le P$, and put
\[
\begin{aligned}
 \delta&=\TC((X^c,E_c)_{c=1}^3)+H(B\mid E,W_1)
 +\TC((W_i)_{i=1}^P)
 \\
 &\quad+\sum_{i=2}^P [I(W_1;V_i')+H(W_1\mid W_i,V_i')] .
\end{aligned}
\]
Subtracting the total correlation of the evidence from that of the three pairs yields
$M-H(B\mid E)$, so $M\le H(W_1)+\delta$. Also $H(W_1)\le H(W_i)+I(W_1;V_i')+H(W_1\mid
W_i,V_i')$. Summing over $i$, use $\sum_i H(W_i)\le H_*+\TC((W_i)_i)$, where $H_*$ is the
joint entropy of the enlarged tuple. This gives
\[
                M\le H(W_1)+\delta\le H_*/P+2\delta.
\]
In the finite model take $W_1$ to be the $3Q$ omitted bits of $B$, extend the underlying
independent bits of the six frames to $3PQ$ bits, and partition the rest into groups $W_i$ of
$3Q$ bits. Take $V_i'=W_i+W_1$ over the binary field. This gives $\delta=0,\ H_*=PM$.

\begin{prop}\label{prop:entropy}
The integer linear entropy forms
\[
       L_1=X_0-1000e-2\delta,\qquad L_2=Z_0-1000e-2\delta
\]
therefore satisfy
\begin{equation}
       \sup_{H_*>0}(q L_1+L_2)/H_*=f(q)/P.
\end{equation}
For every $q\ge0$ binary linear laws with $H_*>0$ approach the supremum.
\end{prop}
\begin{proof}
For any joint law, \eqref{eq:upper} and $f(q)\le q+1$ give
\[
 qL_1+L_2\le f(q)M-2(q+1)\delta\le f(q)H_*/P.
\]
In the finite models above both defects vanish and $H_*=PM$. By \eqref{eq:finite}, the ratio
is $f_N(q)/P$, which tends to $f(q)/P$.
\end{proof}

\section{An entropy inequality on three typed graphs}\label{sec:blocks}

We next realize the two entropy forms by a common base graph and two competitors. We give the
transfer for a general pair of forms. It adapts the balancing and graph constructions of Chen
\cite[\S\S7--8]{bag}. For densities we must also account for the entropy cost of every vertex.

\begin{prop}\label{prop:transfer}
Let $L_1,L_2$ be integer linear entropy forms on a finite nonempty index set $I$. Suppose for
each $q\ge0$ that
\[
             qL_1+L_2\le r(q)H(I),\qquad 0\le r(q)\le q+1
\]
on every finite law, with the bound after division by $H(I)>0$ approached by binary linear
laws. Then there are three connected simple graphs of equal order and size and positive
integers $k>1,D$, all computable from the two forms, with
\[
                     F_c(q)=\frac{r(q)}k,\qquad
                     F_d(q)=\frac{r(q)}{kD}
\]
simultaneously for all $q\ge0$. The diameter can be two and the vertex connectivity arbitrarily large.
\end{prop}

\subsection{Removing the modular part}

For an entropy vector $g$ indexed by a finite set $M$, put
\[
 b(S)=g(S)-\sum_{i\in S}g(i\mid M\setminus\{i\}).
\]
The balanced vector $b$ is almost entropic, meaning that it belongs to the closed conic hull
of finite-law entropy vectors. We recall the argument of \cite[Lemma~5]{bag}. For a law
uniform on the support of each projection, every coordinate $i$ has a constant positive fiber
size $m_i$ given the others. Randomly color its values independently into $m_i$ colors. For a
uniform fiber, two independent samples coincide with probability $1/m_i$ and otherwise have
equal colors with probability $1/m_i$ over the coloring. The expected conditional collision
probability is at most $2/m_i$ by considering pairs in a fiber. Entropy dominates minus log
collision probability by Jensen, so some coloring $Z_i$ satisfies $H(Z_i\mid X_{-i})\ge\log
m_i-1$. In the chain expansion of $I(X_S;(Z_i)_i)$, a term with $i\in S$ differs from $\log
m_i$ by at most one, since the preceding colors are determined by the other coordinates. Each
other term is at most one by the same reasoning. Thus the conditional entropy vector given
all colors differs from $b$ by at most $|M|$ in each coordinate. It belongs to the cone by
averaging over the colors. Independent powers, division by the power and closure remove this
error. For rational laws, sample uniformly from sufficiently long sequences with the
prescribed type. Every projection is uniform by permutation symmetry. Stirling's formula
applied to the multinomial coefficients yields the original entropies after dividing by
sequence length and passing to the limit. Continuity handles arbitrary finite laws.

\subsection{A block of stars}

Let $\cU$ consist of the singletons in $I$ and the nonempty sets appearing in either $L_1$ or
$L_2$. Add a fresh variable $y_T$ for each $T\in\cU$, obtaining a list $J$. Triple each
variable of $J$ to obtain $M$ of size $m$, writing $\widehat A$ for the union of the triples
from $A\subseteq J$. For any entropy vector $g$ on $M$, let $b$ be as above and
$u(A)=b(\widehat A)$. By grouping, $u$ is almost entropic. In particular the assumed bound
applies to its restriction to $I$, by linearity and closure. Use singleton arguments without
braces and write $u(A\mid B)=u(A\cup B)-u(B)$. Define
\[
 P_0=\sum_{j\in J}\sum_{i\in\widehat j}(u(j)-b(i)),\qquad
 Q_0=\sum_{T\in\cU}u(J\mid T,y_T).
\]
Both are nonnegative by monotonicity of almost entropic vectors. Regard the coordinates as
leaves, with one distinct type each. A block adds a center of its own type for each
occurrence in the multiset $\cS$ specified below. Join each center to the leaves of its set.

\begin{itemize}
\item Use $M$ and each $M\setminus\{i\}$ once.
\item For every $T\in\cU$ use $\widehat T$ and $\widehat{y_T}$ once. For $|T|>1$ add three
more copies of $\widehat T$.
\end{itemize}

Every leaf appearing in a star has a companion from its own triple in that star. Write
$D=m+4|\cU|$, $K=5+m|\cS|$. Since $b(M\setminus\{i\})=b(M)$,
\begin{equation}\label{eq:balance}
 \begin{aligned}
 \sum_{i\in M} b(i)-b(M)+\sum_{S\in\cS} b(S)
 &=m u(J)+4\sum_T(u(T)+u(y_T))-P_0\\
 &\ge D u(J)-4Q_0-P_0 .
 \end{aligned}
\end{equation}

Indeed the terms from all full and one-coordinate-deleted stars contribute $(m+1)u(J)$. In
$\sum_i b(i)$ each triple contributes three copies of its joint entropy less its contribution
to $P_0$. The singleton stars and the three additional stars for larger sets therefore leave
four copies of $u(T)+u(y_T)$ for every $T$. Finally $u(T)+u(y_T)\ge u(J)-u(J\mid T,y_T)$.

\subsection{Detachment and identification}

For each $i=1,2$ expand $-L_i(u|_I)+K(P_0+Q_0)$ in ordinary coordinates $g(S)$. Each leaf
index has zero net multiplicity. Indeed for a fixed leaf $j$ the modular vector
$g(S)=\mathbf 1_{\{j\in S\}}$ has $b=0$, and evaluation on this vector gives the net multiplicity.
Combine like terms and discard the empty entropy. All remaining positive terms use sets in
$\cS$. In fact $L_i$ uses only the sets $\widehat T$, and the positive terms of
$P_0$ use triples. For $Q_0$ the positive term before balancing uses $M$. Expanding
the subtracted conditional entropies introduces only $M$ and its one-coordinate
deletions. For each star instance include $K$ extra pairs
$+g(S)-g(S)$, assigning the positive occurrence to that specific center. Other positive
occurrences can use any matching center. We retain the added pairs in both lists. With total positive
and negative list lengths $p_+$, $p_-$, put $k=1+\max_i(p_{+,i}+2p_{-,i})$.

A type is just a label prescribing a common set of allowed images. The base typed pattern
consists of $k$ disjoint blocks. To form each competitor independently apply these operations
on disjoint allocations of the blocks.

\begin{itemize}
\item For each positive occurrence detach the corresponding star center from a block, keeping
its star on fresh leaves with the same types.
\item For each negative occurrence use two blocks, identifying the indicated leaves between
them, one by one according to type. All centers remain distinct.
\end{itemize}

For each leaf type a detachment adds one vertex and an identification removes one whenever that type occurs. Zero net multiplicity gives equal vertex counts by type. All edges remain distinct, so the
sizes agree too. Every vertex retains a neighbor of another type, even if the full star was
detached.

\subsection{Uniform bounds with arbitrary restrictions}

In any finite host of order $N$ restrict the image of each type to any subset, allowing
overlaps. Let $z>0$ be the number of maps of a single block under these restrictions, $v$ the
block order, $q_0=z^k$ and $q_1,q_2$ the two competitor counts. Take the uniform law of a
block map with leaf images $X_i$, center images $A_S$, and leaf entropy vector $g$. For each
star occurrence $S$ define
\[
 \epsilon_S=\sum_{i\in S}H(X_i\mid A_S)-H(X_S\mid A_S),
 \qquad p=K(P_0+Q_0+\sum_S\epsilon_S).
\]

Detachment increases log count by at least $g(S)+\epsilon_S$. Take the marginal excluding
that center and independently sample the detached star from the center law, with leaves
conditionally independent given the center, preserving each incident pair marginal. The
support consists of legal maps. Relative to uniform block entropy, the gain is the mutual
information of the center with the remaining map plus $\sum_{i\in S}H(X_i\mid A_S)$. The
mutual information is at least $I(A_S;X_S)$, proving the bound. When identifying on $S$,
sample $X_S$ once and complete two maps independently given it. The entropy is $2\log
z-g(S)$. Since entropy is at most log count we obtain
\begin{equation}\label{eq:edited}
                   \log(q_i/q_0)\ge -L_i(u|_I)+p \qquad (i=1,2).
\end{equation}
Both competitors therefore have positive counts when the base does.

For densities put $a_0=v\log N-\log z$. For $i\in S$, $I(X_i;X_{S\setminus\{i\}}\mid
A_S)\le\epsilon_S$. Thus
\[
 H(X_i\mid A_S)
 \le g(i\mid S\setminus\{i\})+\epsilon_S
 \le g(i\mid M\setminus\{i\})+P_0+\epsilon_S .
\]
Indeed $b(i\mid S\setminus\{i\})\le u(j)-b(i')$ by submodularity, where $i'$ is a companion
in $S$ from triple $j$. Summing the conditional bounds over $i\in S$ gives
\[
 I(A_S;X_M)\ge g(S)-\sum_{i\in S}H(X_i\mid A_S)
                  \ge b(S)-m(P_0+\epsilon_S).
\]

The entropy $\log z$ is at most $g(M)+\sum_S H(A_S\mid X_M)$. Using $\log N$ as an upper
bound for each vertex entropy, then \eqref{eq:balance}, yields
\[
 \begin{aligned}
 a_0&\ge\sum_i g(i)-g(M)+\sum_S I(A_S;X_M)\\
 &\ge D u(J)-4Q_0-(1+m|\cS|)P_0-m\sum_S\epsilon_S
 \ge D u(J)-p .
 \end{aligned}
\]

Use $\alpha=q/(q+1)$ and $\rho=r(q)/(q+1)\in[0,1]$. Write $Q=q_1^\alpha q_2^{1-\alpha}$,
omitting a zero-weight factor. Taking the weighted sum in \eqref{eq:edited} gives
\[
 \log(Q/q_0)\ge -\rho u(J)+p .
\]
For counts use $u(J)\le g(M)\le\log z$. For densities the preceding bound gives $D u(J)\le
a_0+p$, and $1-\rho/D\ge0$. Consequently
\begin{equation}\label{eq:typed}
 Q\ge q_0^{1-\rho/k},\qquad Q/N^{kv}\ge(q_0/N^{kv})^{1+\rho/(kD)} .
\end{equation}
These hold also with zero base count. In particular $k>1$ from the extra pairs. The modular
correction cancels in the difference $\sum_i g(i)-g(M)$ used above.

\section{Removing the types}\label{sec:markers}

We use an auxiliary graph for each type, following the method of \cite[\S8.2]{bag}. Use a
clique of $r\ge8$ anchors. On $r-1$ labels take the tree with three arms of lengths $1,2,r-5$
at its center. Each tree edge with the remaining special label gives a triple. The family has
trivial stabilizer because the special label is its only common member and the tree has no
nontrivial automorphism. Use a different triple for each type, taking $r$ sufficiently large.
Add markers for all triples, including unused ones. For type $c$, let $D_c$ be its set of
$r-3$ complementary anchors.

The marker consists of a five-cycle $v_i$, five clones $u_i$ adjacent to $v_{i-1},v_{i+1}$,
and a root
adjacent to the clones. It is triangle-free and needs four colors. In a three-coloring
recoloring each cycle vertex of the root color with its clone's color would two-color the
cycle. Four suffice. Deleting the root permits three colors by copying a cycle coloring to
the clones. Deleting a cycle vertex permits two colors on the path and a third on the clones,
with the root using a path color. Deleting $u_i$ permits color three on the root and $v_i$,
alternating the other two on the remaining path and copying cycle colors to surviving clones.
Only the root has degree five in the marker.

Join every marker vertex to all of its complementary anchors. Join each typed vertex to its
complementary anchors and its marker root. Call the resulting graphs $G_0,G_1,G_2$ in base
and competitor order. They have equal orders and sizes. All complementary sets intersect,
giving diameter two. Deleting fewer than $r-3$ vertices leaves every remaining exterior
vertex adjacent to the surviving clique.

\subsection{Summing the inequalities}

For each assignment of the common anchors and markers, the remaining vertices have
type-dependent allowed sets given by common neighborhoods. Invalid assignments contribute
zero. H\"older gives
$\sum Q\le(\sum q_1)^\alpha(\sum q_2)^{1-\alpha}$. Subadditivity of $t^{1-\rho/k}$ and
\eqref{eq:typed} give
\[
          h_1^\alpha h_2^{1-\alpha}\ge\sum Q
                \ge\sum q_0^{1-\rho/k}\ge h_0^{\,1-\rho/k}.
\]
For densities, apply the same H\"older inequality to the average over all assignments sampled
uniformly with replacement, followed by Jensen for the convex power $1+\rho/(kD)$ of the
normalized base count. This gives
\[
            t_1^\alpha t_2^{1-\alpha}
                 \ge \mathbb E\big[(q_0/N^{kv})^{1+\rho/(kD)}\big]
                 \ge t_0^{\,1+\rho/(kD)} .
\]
Taking logarithms and multiplying by $q+1$ gives the upper bounds in
Proposition~\ref{prop:transfer}. If the base maps into the host then so do both competitors.
Rotating the five-cycle and corresponding clones in one source marker fixes all attachments,
and cannot preserve a map into a loopless host because it rotates adjacent vertices. Thus
$h_0>0$ implies $h_0>1$. Also $t_0<1$, since any constant map collapses an edge.

\section{Sharpness on finite hosts}\label{sec:sharp}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:transfer}]
Take the binary linear laws approaching the specified direction, with joint entropy $a_*$
tending to infinity by independent powers if necessary. For each $T$ take $y_T$ to read a
basis of a vector-space complement of the forms in $T$ within the span of all original linear
forms. Then $y_T$ is independent of $X_T$, and together they recover the full tuple. Repeat
every variable three times identically. The resulting entropy vector $g$ satisfies $b=g$
because another copy determines each coordinate. Thus $u(J)=a_*$, $P_0=Q_0=0$, and
\eqref{eq:balance} is an equality with right side $Da_*$. Every projection is uniform on its
support.

Build a typed host with each coordinate type consisting of its possible values, and each
center type consisting of the supported rows for its projection. Join a row only to its
displayed leaf values. Every block map respecting the types is determined by a supported full
row, and every such row works. The same remains true after removal of a single center. If the
removed center is the full one, each one-coordinate deletion still has a supported row. Each
pair of coordinates within a triple agrees because some deletion retains both. Any single
deletion displays every variable of $J$ and uniquely recovers the supported full row by
copying the missing value.

It follows that detachment multiplies the typed count by $2^{g(S)}$. Identification divides
the independent count by $2^{g(S)}$ because projection fibers have constant size. All signed
operations therefore contribute their exact entropy coefficients, including the canceling pairs.

Attach anchors and markers to the host as in Section~\ref{sec:markers}. The exterior is
triangle-free because the typed part is bipartite and a marker root attaches to a single
independent type. The anchor clique is the only $r$-clique because the exterior is
triangle-free and each exterior vertex has $r-3$ anchor neighbors. Every map of the anchor
system thus permutes the clique. The common neighborhood of any $r-3$ anchors consists of the
remaining triangle and a disjoint exterior part of that type, if present. Every marker is
connected and needs four colors. This forces preservation of the family of types and hence
fixes the clique pointwise. The exterior part for a particular type consists of its marker
with possible extra leaves at the root. Omitting any marker vertex would leave a
three-colorable image. Thus each marker maps by an automorphism fixing its root. A typed
source vertex sees its own marker root as well as its complementary anchors, excluding all
anchors. It has a neighbor of another type, which must also land outside the anchors in the
exterior part of that other type. Since edges between different exterior types use typed
vertices at both ends, the source vertex must map to a typed vertex of its own type. This
proves that the only extra multiplicity is a positive constant $c$ for the marker automorphisms.

For the resulting host,
\[
             h_0=c2^{ka_*},\qquad h_i/h_0=2^{-L_i(u|_I)}\qquad(i=1,2).
\]
For densities give each anchor and marker vertex weight one and each typed vertex the
reciprocal of its type's support size. Let $W$ denote the total weight, constant throughout
the sequence. Realize these rational weights by a finite simple blowup, with independent
clone classes in the indicated proportions. Densities are the weighted sums of products over
the original homomorphisms, divided by $W$ to the source order. Type counts agree between all
three sources, so the density ratio is unchanged. The weighted base count per block is
$2^{a_*-\sum_i g(i)-\sum_S g(S)}=2^{-Da_*}$ by \eqref{eq:balance}. Consequently for the
blowup $H'$ and common order $v_*$,
\[
            t_0=cW^{-v_*}2^{-kDa_*},\qquad t_i/t_0=2^{-L_i(u|_I)}.
\]
These are finite hosts in both cases. Divide through by $a_*$ in the logarithms and pass to
the limit. The two suprema are at least $r(q)/k$ and $r(q)/(kD)$, proving sharpness. Only the
host and the approximating laws can depend on the direction $q$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:formula}]
Apply Proposition~\ref{prop:transfer} to the forms in Proposition~\ref{prop:entropy}, with
$r(q)=f(q)/P$. The estimate $f(q)\le q+1$ verifies the required bound. Set $K_c=Pk$ and
$K_d=PkD$. The construction uses the finite transition table of the program, and no halting
decision enters the construction of the graphs.
\end{proof}

\section{Exact values and arithmetic in the cone}\label{sec:logic}

\subsection{Approximation and exact recovery}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take a computably enumerable complete set $A_0\subseteq\Z_{>0}$ and apply
Theorem~\ref{thm:formula} to $A=\{4j:j\in A_0\}$. The factor four will also be used for
Theorem~\ref{thm:logic}. With $m=\lfloor q\rfloor$, the ordinary part of \eqref{eq:profile} equals
\[
       q\sum_{n=1}^m4^{-n}+\sum_{n>m}n4^{-n}
       =\frac{q(1-4^{-m})}{3}
              +4^{-m}\left(\frac m3+\frac49\right).
\]
At most one positive integer $n$ satisfies $|q-n|<1/2$. At the endpoints the correction
vanishes. By \eqref{eq:beta}, every correction at a rational $q$ is rational. Running the
program at the possible index $n$ for $p$ moves and returning zero for the correction if it
has not halted incurs error at most $4^{-n-1}2^{-p}$. The same accuracy suffices after
division by either normalization. The slopes of the individual terms lie in $[0,4^{-n}]$,
giving the uniform Lipschitz constant $1/3$ for $f$.

Given an exact value of either exponent at $j$, we compute $f(j)$ and compare it to $B_j$.
The strict comparison decides $j\in A$. Conversely, an oracle for $A$ tells us whether to
simulate the one possible computation to termination and then use \eqref{eq:beta}. Thus the
exact-value functions on integer inputs, and also on rational inputs, have precisely the
Turing degree of $A$.
\end{proof}

\begin{cor}
For this triple each validity problem in \eqref{eq:tests} is co-computably-enumerable
complete. On the false instances there is no computable upper bound for the order of a
smallest counterexample, as a function either of $j$ or of the bit length of the exponents
after clearing denominators.
\end{cor}
\begin{proof}
Validity is equivalent to nonmembership in $A$. A violating host can be checked by integer
comparisons after clearing exponents and density denominators. Either proposed bound would
decide validity by exhaustive search over all hosts up to the bound.
\end{proof}

\subsection{The upper boundary}

Fix one of $T_c,T_d$ and its normalization $K=K_c$ or $K_d$. Use the coordinates $(z,x,y)$ of
the introduction. The change from log counts $(a_0,a_1,a_2)$ is
$(a_0,a_0-a_1,a_0-a_2)$, and that from negative log densities is
$(a_0,a_1-a_0,a_2-a_0)$. These are invertible integer linear maps. Denote the transformed
cone by $C$. Its slice at $z=1$ satisfies
\begin{equation}\label{eq:boundary}
                    qx+y\le f(q)/K \qquad(q\ge0).
\end{equation}
The support value is sharp by \eqref{eq:profile} and passage to the closure.

\begin{lem}\label{lem:slopes}
The absolute slopes of the nonvertical straight segments of positive length on the upper
boundary of this slice in $x,y>0$ are exactly
\begin{equation}
     S=\Z_{>0}\ \cup\
           \{n-1/2,\ n+1/2:n\in A\}.
\end{equation}
\end{lem}
\begin{proof}
On every bounded interval $f$ is piecewise affine with finitely many pieces, since the
remaining tail is constant. At $n\ge1$ the jump in the derivative is $4^{-n}(1-\beta_n)$. At
$n\pm1/2$ the corresponding additional jump is $4^{-n}\beta_n/2$ when $n\in A$. The choice of
$A$ keeps these additional points distinct. The first slope is zero and the slopes tend to
$\sum_{n\ge1}4^{-n}=1/3$.

On an open interval where $f(q)=s q+t$, the point $(s/K,t/K)$ belongs to the slice. To see
this, take a sequence approaching equality at an interior direction $q$ and use
\eqref{eq:boundary} at $q-\epsilon,q+\epsilon$ in the same interval. The two nonnegative
slacks have mean tending to zero, so both tend to zero. The two lines have distinct normals
and the sequence converges to their intersection. Closure proves the assertion.

At a breakpoint $q_0$, the two neighboring points lie on the supporting line of normal
$(q_0,1)$. Convexity fills the segment between them, and the supporting inequality forces
this segment to be the upper boundary throughout its projection. The successive abscissas
increase from zero to $1/(3K)$. The intercepts are positive at every finite stage, since the
tail contributes a strictly positive constant and each selected return has nonnegative
intercept. The first segment therefore also has a portion in the open quadrant.

No point of the slice can have $x>1/(3K)$ by \eqref{eq:boundary} at infinity. At equality of
the abscissa we have $y\le0$, since $f(q)-q/3\to0$. This accounts for the entire upper
boundary in the open quadrant. Its segment slopes are the negatives of the breakpoints just
listed.
\end{proof}

\subsection{Defining integer ratios using addition}

For $z,x,y>0$ put
\[
 U(z,x,y)\quad\Longleftrightarrow\quad
 C(z,x,y)\ \land\ \forall t\,(C(z,x,t)\Rightarrow t\le y).
\]
For $u,v>0$ define $R(u,v)$ by
\[
 \exists z,x,y\ \bigl(U(z,x,y)\land U(z,x+u,y-v)
                  \land U(z,x+2u,y-2v)\bigr).
\]
In this formula positivity is part of $U$. Since the boundary is concave, equality of the two
successive secant slopes forces the boundary to be affine across the two intervals.
Conversely any segment of the indicated slope can be dilated so that it contains two
successive increments $(u,-v)$. By Lemma~\ref{lem:slopes} we have $R(u,v)$ exactly when
$v/u\in S$.

The relation
\begin{equation}
                 D(u,v)\quad\Longleftrightarrow\quad
                         R(u,v)\land R(u,3v)
\end{equation}
now expresses $v/u\in\Z_{>0}$ on positive inputs. Indeed every integer passes both tests.
Tripling an additional slope gives $12j\pm3/2$, which lies outside $S$ because every member
of $A$ is divisible by four.

\begin{proof}[Proof of Theorem~\ref{thm:logic}]
Choose a positive unit $e_0$ by existential quantification and use it as $1$ in the following
formulas. The positive integers in these units are defined by $D(e_0,v)$, and $D$ restricted
to them gives divisibility. The least positive common multiple of $n,n+1$ is $n^2+n$. This
defines the square function. The identity $2mn=(m+n)^2-m^2-n^2$ defines multiplication.
Adjoin zero to obtain ordinary arithmetic.

We require multiplication of a real by a specified natural number as well. In the chosen
units a positive real $x$ is rational exactly when $D(x,m)$ holds for some positive integer
$m$. For positive irrational $x$ and positive integer $n$, define $y=nx$ by
\[
                        D(x,y)\land D(x+1,y+n).
\]
If the multipliers in these two tests are $k,l$, then $(k-l)x=l-n$, so $k=l=n$. Every real is
a difference of two positive irrationals, since only countably many choices of the first
summand are forbidden. Taking differences of the corresponding products gives multiplication
by $n$ on all reals. The zero multiplier is immediate.

Represent a subset $B\subseteq\N$ by $\sum_{j\in B}2\,3^{-j-1}$. Require that for every $k$
there is an integer $m$ with a length-$k$ ternary expansion using only zero and two, allowing
leading zeros, such that
\[
                           m\le 3^k x\le m+1 .
\]
The allowed closed intervals are disjoint at each level, and the interval of a longer valid
prefix lies in that of its shorter prefix. They define compatible digits, and all subsets
occur. Membership of $j$ is the test that the last digit of the prefix of length $j+1$ is two.

For completeness, ordinary arithmetic can quantify over the finite lists in these tests. For
prescribed entries $a_0,\ldots,a_k$ choose $b$ larger than the entries and divisible by
$(k+1)!$. The integers $1+(i+1)b$ are pairwise coprime, since any common prime would divide
$j-i$ and hence $b$. The Chinese remainder theorem gives a single integer whose residues
modulo these moduli are the entries. Remainders are definable with addition and
multiplication. Thus two integers suffice to quantify over such lists, including powers
obtained by the recurrence $p_{i+1}=3p_i$ and prefixes obtained by adjoining one digit. This
gives an effective translation of full second-order arithmetic into first-order sentences
about the cone. Every choice of $e_0>0$ gives the same interpretation up to scaling.

Conversely, use subsets of $\N$ to code rational Cauchy names with prescribed error bounds.
The ordered additive operations are arithmetical on names. For cone membership it suffices
that for every precision there is a positive rational multiple of a finite-host log vector
within the given open tolerance. This is arithmetical in the name, since host counts are
computable integers and logarithms of positive rationals admit effective rational
approximations. This translates the first-order theory back to full second-order arithmetic.

Finally, for two graphs, normalize the nonzero vectors in the nonnegative quadrant by the sum
of their coordinates. The resulting closed section is an interval, possibly a point. The zero
cone is immediate. The endpoints of a nonempty section are the infimum and supremum of the
corresponding normalized finite-host coordinates. Both have Cauchy names computable with the
halting oracle, by testing for strict rational threshold crossings. The cone is definable in
a real closed field using just those two parameters. Effective real quantifier elimination
\cite{tarski} reduces its first-order theory to polynomial sign tests in those parameters,
decidable with one further Turing jump. The same reasoning applies to one graph. These
theories are arithmetical, whereas full second-order truth includes true first-order
arithmetic, which is not arithmetical by Tarski's undefinability theorem \cite{truth}.
Moreover, real quantifier elimination precludes a definable infinite discrete subset of the
line with any finite list of real parameters. This proves minimality.
\end{proof}

\appendix
\section{Proof of the local simulation lemma}\label{sec:local}

We prove Lemma~\ref{lem:local} using the three columns, local readouts and masks of Chen
\cite[\S\S2.1--2.4]{linear}. We specify the maps on retained positions so that the same
construction treats one-sided pushes, one-sided pops and two-sided machine moves. All random
variables have finite alphabets. A readout or a mask in the construction is a named variable,
with the required information properties expressed by terms in $\Delta$.

\subsection{The two site types}

Use two parity types $z=0,1$, with three columns $c\in\Z/3$ per type. The frame variables are
$X_z^c$. Each frame has a control readout $Q(q)$ for each control, symbol readouts $R_d(a)$
for each side and letter including bottom, and an extra readout $L_d$ per side. Each outgoing
direction has a variable $D_{d,z}^c$ on its directed edge in that column. Column and parity
indices will often be suppressed. Even when two directed edges use the same pair of parities,
the two directions have distinct names.

Charging $U\mid V$ means including $H(U\mid V)$ in the sum defining $\Delta$. Likewise charge
mutual informations directly. Let $B_z$ be the three frames at a site, and $A_z$ the full
site packet, including the site masks below. Charge
\[
        I(A_0;A_1),\quad \TC(B_z),\quad H(A_z\mid B_z)
\]
with the latter two at each parity. Charge each readout given its own frame, each $D$ given
its two frames in the same column, and the arriving $L_d$ at $z+d$ given $D_{d,z}$. Charge
$R_-(\bot)\mid Q(q)$ in both parities and each column for every designated entry $q$.

Sample successive site packets on a finite interval by the Markov chain with the given
adjacent pair marginals, reversing their order with parity. On each adjacent pair sample all
its edge variables jointly conditional on the two packets, independently for different
physical edges. The conditional law uses the original variables for that directed pair of
sites in both directions. In particular the two copies of a parity on opposite sides of a
given site are different sites. The tests below involve one site or one edge with its
endpoints and hence keep their original probabilities. Every even translate has the same
subinterval law. Total correlation of packets on an interval of length $m$ is
$(m-1)I(A_0;A_1)$. By restriction and the within-site charges the total correlation of all
separate frames there is at most $2m\Delta$.

In column $c$ take the evidence $E^c$ consisting of the prescribed control readout at the
head, each symbol readout at its physical site on each active stack, and $D$ on each step
from a symbol to its successor through the bottom. The potential is
\[
                       \phi=\sum_{c\in\Z/3} H(X_h^c\mid E^c).
\] This gives the bounds on $\phi$, the empty potential assertion and the entry comparison.
For example the additional information gained by adjoining the left bottom readout to the
evidence at entry is at most $H(R_-(\bot)\mid Q(q))$ per column. An empty active word uses no
edge.

\subsection{Instruction tests}\label{sec:tests}

For a fixed rule assign its slots distinct columns. Include all three cyclic rotations and
both head parities. For a given placement write $X_z$ for the source frame tuple, $Y_z$ for
the destination frame tuple, $G_h$ for the bundled source guard readouts consisting of the
prescribed controls and active top symbols. Bundle other readouts in the indicated slots too,
with primes for the destination slots.

Use a fresh tuple $T$ on the edge $h,h'$ or at the head site if stationary. For every active
side introduce fresh site tuples $P_{d,z}$ for both physical parities. Use names specific to
the rule, placement and starting parity. The central mask tuple consists of $T$ and, on a
push to side $p$, $P_{p,h}$. Charge its mutual information with the source frames on the
central sites and its conditional entropy given all frames there. Charge $I(P_{d,z};X_z)$ and
$H(P_{d,z}\mid B_z)$ on both parities. Charge the decoder $X_h\mid G_h,T,Y_{h'}$.

Include the following conditional entropy charges, writing ``recover'' for a test of the form
output given listed inputs.

\begin{enumerate}
\item From $G_h,T$ recover the target control readouts at $h'$, the prescribed new pushed top
and the new bottom symbol for an empty pop. If stationary recover $P_{d,h}$ from the same
inputs. For a nonempty pop in direction $s$ recover $P_{s,h'}$ given $G_h,T,D_{s,h}$.
\item For a push onto side $p$, recover the new first edge $D'_{p,h'}$ given $G_h,T,P_{p,h}$.
\item On every retained old position on side $d$, put $U_z=L_d$ at positive old depth and
$U_h=G_h$ at a retained old head. The latter applies only to a stationary or pushed stack. Recover
\[
       R'_d(a)\mid U_z,P_{d,z},R_d(a),
 \qquad D'_{d,z}\mid U_z,P_{d,z},P_{d,z+d},D_{d,z}.
\]
\end{enumerate}

The symbol tests use each possible old letter at positive depth and only the prescribed top
at the head. The edge test applies to edges from that retained position to the next deeper
position. A position promoted by a pop is retained. The old top and first edge on a popped
stack are discarded. This is a finite list indexed by parities, slots, instructions, symbols
and head versus positive depth. The actual positive depth need never be named.

\subsection{The inequality for an arbitrary law}

Let $E,E'$ be the combined evidence in source and destination slots. Let $V$ consist of the
central masks and the site mask of each positive old depth outside the central sites. These
are on disjoint blocks consisting of the central block and the remaining singleton sites. Let
$X_*$ be all the source frames in the union of occupied positions. Each slot's evidence
contains at most $3m$ readouts and edges, so $H(E\mid X_*)\le3km\Delta$.

The sum of individual source conditional entropies exceeds $H(X_h\mid E)$ by at most the
total correlation of the pairs consisting of each head frame and its own evidence. Enlarge
each pair by its column of source frames on the union. Total correlation can only increase
under this enlargement, and is now bounded by $(2+3k)m\Delta$ using the frame bound and the
individual evidence costs.

Writing $X_b$ for source frames on a block, the chain rule gives
\[
 I(V;X_*)\le \sum_b I(V_b;X_b)+
   \TC\big((V_b,X_b)_b\big)\le 4m\Delta.
\]
Indeed the first sum costs at most $m\Delta$. The second is bounded by total correlation of
all frame blocks, at most $2m\Delta$, plus the conditional entropies of their masks given
their own full blocks, at most $m\Delta$. In particular
\[
 I(V;X_h\mid E)\le I(V;X_*,E)
        \le I(V;X_*)+H(E\mid X_*)\le (4+3k)m\Delta.
\]

From $E,V$, first use the incoming source edges for all old positive-depth $L$ readouts. The
central tests supply the site masks required at the head or a promoted depth. The tests in
Section~\ref{sec:tests} then supply every target symbol, edge and control. Sequential
conditioning costs at most $km$ charges for the $L$'s, two central mask charges and $3lm$
target charges. Thus
\[
                 H(E'\mid E,V)\le(k+2+3l)m\Delta .
\]
The sum of the destination conditional entropies is at least $H(Y_{h'}\mid E')$ by the chain
rule. Conditioning and then applying the decoder gives
\[
\begin{aligned}
 H(Y_{h'}\mid E')&\ge H(Y_{h'}\mid E,V)-H(E'\mid E,V)\\
 &\ge H(X_h\mid E)- I(V;X_h\mid E)\\
 &\qquad-\Delta-H(E'\mid E,V).
\end{aligned}
\]
Subtracting shows that the source exceeds the destination by at most $100m\Delta$ in one
placement. Sum the three rotations so every column is used once per slot. The resulting bound
$300m\Delta$ implies \eqref{eq:local}.

For a single array of potentials on the whole integer line, use intervals $[-s,s]$ as $s$
increases. The joint distribution on the original finite list is fixed. All potentials are
bounded by the same sum of frame entropies. Extract a diagonal subsequence in the countably
many real coordinates indexed by finite configurations and head sites. Each fixed comparison
holds eventually on these intervals and hence in the limit, including translation by any even
integer. The empty tests at zero retain their prescribed values.

\subsection{The binary linear model}

Give each root a basis vector and use one additional basis vector for each positive depth on
either stack of that root, including a positive-depth bottom. The root itself serves as depth
zero on both sides. Let $S_d$ send a position one step deeper on side $d$, killing a last
position and any positive position on the opposite side. Use six independent uniform binary
vectors on this basis as frames. Use coordinate projections as readouts, specified by what
they omit.

\begin{itemize}
\item $Q(q)$ hides roots with control $q$.
\item $R_d(a)$ hides roots with top $a$ on that side and positive positions on the same side
carrying $a$.
\item $L_d$ hides all positive positions of that side.
\end{itemize}

In each column define the edge by
\[
                      D_{d,z}=X_{z+d}-S_d X_z.
\] It reveals the arriving $L_d$ since the range of $S_d$ is supported on positive positions.
The common kernel of the guard is the direct sum of the matching root subspaces across the
source slots.

For each placement define a linear map $J$ by the prescribed injection of matching source
roots to destination roots in their slots, extended by zero on other basis vectors. Define
$B_d^*$ by the same assignment taking old positions of side $d$ to their corresponding
retained positions on the target side. This increases depth by one on a push and decreases it
by one on a pop. Stationary positions have the same depth. Include the retained old root on a
push or stationary rule. A promoted position goes to a target root. Kill all other
coordinates, including the old head on the popped side. Put
\[
          T=Y_{h'}-JX_h,\qquad P_{d,z}=Y_z-B_d^*X_z .
\]
The slot columns are disjoint. On a push the two target tuples in the central list are at
different parities. Independence and uniformity therefore give all mask independence charges
zero. All site quantities are functions of their local frames, and the two parities' site
packets are independent. Directed-edge quantities are functions of the requisite frames. The
entry charges vanish by the empty left-stack assumption.

It remains to check recovery. When $G_h$ is fixed, a change of $X_h$ is supported on matching
source roots. Its $J$-image is given by $T,Y_{h'}$, so the decoder works by injectivity. At
fixed $G_h,T$ the change of $Y_{h'}$ is supported on the assigned destination roots. The
control and new pushed or empty-pop readouts hide these roots. For a stationary rule
$B_d^*=J$ on those source changes. For a nonempty pop $B_s^* S_s=J$ on them, so fixing the
source edge as well determines the promoted mask. On a push $B_p^*=S_pJ$ on these changes, so
the new first edge is determined by $G_h,T,P_{p,h}$.

For the retained tests a variation preserving $U_z$ is supported either on the guarded roots
at an old head or on positive positions of that side. Requiring also the given symbol readout
leaves just the positions with that symbol. Their images under $B_d^*$, if nonzero, have the
same symbol on the target stack, even for a promoted bottom. At fixed mask this gives the
required target readout. For an edge, keeping $D_{d,z}$ fixed makes the next source variation
equal to $S_d$ of the first. At fixed masks the change in the target edge is therefore
\[
                  (B_d^* S_d-S_dB_d^*)\Delta X_z .
\]
This vanishes on the indicated positions by following one basis vector along the retained
stack. At a retained last position both shifts vanish. At the promoted position of a pop the
new position is a root, and its next position is exactly the image of the next old position,
if present. For positive positions of an unmatched root both compositions are zero. Thus
every charge vanishes. The common coordinates hidden from all the empty-word evidence in each
column are exactly the matching roots. Their dimension yields the stated potential and
completes the proof of Lemma~\ref{lem:local}. \hfill$\square$

\end{document}